\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.65em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Whitney jets without a Schauder basis},pdfsubject={Two windows for null sequences and the splitting of the value map}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\hypersetup{bookmarksdepth=2}
\newcommand{\NN}{\mathbb N}
\newcommand{\E}{\mathcal E}
\newcommand{\V}{\mathcal V}

\newcommand{\J}{\mathcal J}
\newcommand{\spa}{\mathrm{SpA}}

\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={Whitney jets without a Schauder basis}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Whitney jets without a Schauder basis\par}
\medskip
{\large Two windows for null sequences and the splitting of the value map\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
The space of smooth Whitney jets on
$\{0\}\cup\{\exp(-2^j):j\ge1\}$ has no Schauder basis.
The kernel and the range of its value map both have absolute
bases. We also construct a rectifiable Jordan curve whose
Whitney space has no basis.

For a null sequence with geometrically separated moduli, we
give a necessary and sufficient condition for the Whitney space
to have a basis. It is also the exact condition for lifting values
linearly and continuously to full jets. In logarithmic distances
one may use points on either side of the current index.
Extension of values to smooth functions on the whole line
is equivalent to the backward condition (B). We give examples
separating the two types of extension. The obstruction uses
Vogt's necessary condition and two cutoffs of the same polynomial.
The positive construction takes the derivatives of a single
interpolation polynomial at each isolated point.
\end{abstract}

\section{The value map and two conditions on a sequence}\label{sec:intro}

Let $K$ be a compact subset of a Euclidean space. We equip
the space $\E(K)$ of full smooth Whitney jets on $K$ with its
usual Fr\'echet topology. Write $\V(K)$ for the restrictions
of smooth functions to $K$, with the quotient topology.
The map $\pi:\E(K)\to\V(K)$ takes the value of a jet.
Our first example concerns
\begin{equation}\label{eq:first}
                   K=\{0\}\cup\{e^{-2^j}:j=1,2,\ldots\}.
\end{equation}

\begin{theorem}\label{thm:first}
For \eqref{eq:first} both outside spaces in the exact sequence
\begin{equation}\label{eq:seq}
     0\longrightarrow\ker\pi\longrightarrow\E(K)
         \xrightarrow{\ \pi\ }\V(K)\longrightarrow0
\end{equation}
have absolute Schauder bases. The middle space has no Schauder
basis, and cannot be a complemented subspace of a nuclear
Fr\'echet space with a basis. In particular \eqref{eq:seq}
does not split.
\end{theorem}

The negative answer occurs also on connected sets.

\begin{theorem}\label{thm:curve}
There is a compact arc in the plane given by an injective smooth
parametrization, regular except at one endpoint, whose Whitney
space has no Schauder basis. The arc can be closed up to give a
rectifiable Jordan curve with the same conclusion.
\end{theorem}

The existence of nuclear Fr\'echet spaces without a basis goes
back to Mityagin and Zobin \cite{MZ}. Vogt \cite{Vogt} gave
a necessary condition $(\spa)$ and applied it to a space of
smooth functions with extra decay requirements on a subset
of the plane. We use this condition on the ordinary Whitney
space itself. Our test functions have two different supports.
The operator in $(\spa)$ has to give them the same output,
even though a derivative at a point of $K$ distinguishes them
by more than the continuity estimates allow.

For null sequences, Goncharov \cite[\S8]{G22} constructed
bases under a subexponential growth hypothesis on the logarithmic
depths and additional regularity assumptions. The survey
\cite[\S11]{G25} distinguishes two splitting questions for
restrictions. Its sequence (11.1) asks for an extension of
values to smooth functions, while (11.2) is \eqref{eq:seq}.
The survey asks about the splitting of (11.2) and the existence
of a basis in the middle space in the remaining growth regime.
Theorem~\ref{thm:test} below answers both questions in that
regime. We relate the hypotheses explicitly in
Section~\ref{sec:examples}. For restriction spaces see also
\cite{G26,FJW}.

\subsection{The tests}
Let $x_j$ be real and nonzero, $j\ge1$. Put
\begin{equation}\label{eq:lac}
 K=\{0\}\cup\{x_j:j\ge1\},\qquad
 r_j=|x_j|=e^{-q_j},\qquad r_1<1,\qquad
 r_{j+1}\le c r_j\quad(0<c<1).
\end{equation}
Both signs may occur. For $j>h$ set
\[
                  B_h(j)=\sum_{i=1}^h q_{j-i}/q_j .
\]
Consider the following two conditions. All parameters in the
quantifiers are positive integers, with $J>h$.
\begin{align}
 &\forall L\ \exists h,J\ \forall j\ge J:
  && B_h(j)\ge L\quad\text{or}\quad
           q_{j+L}\le (1+1/L)q_j . \tag{W}\label{eq:W}\\
 &\forall L\ \exists h,J\ \forall j\ge J:
  && B_h(j)\ge L . \tag{B}\label{eq:B}
\end{align}
In \eqref{eq:W} the choice of alternative may depend on $j$.
The lengths $h$ are fixed before $j$ varies. This uniformity
is important even for sequences of subexponential growth.

\begin{theorem}\label{thm:test}
For every sequence \eqref{eq:lac}, the following assertions
are equivalent.
\begin{enumerate}
\item The value map in \eqref{eq:seq} has a continuous linear
right inverse.
\item $\E(K)$ has a Schauder basis.
\item $\E(K)$ has Vogt's property $(\spa)$.
\item There are an integer $b\ge0$ and a continuous linear
$P\colon\E(K)\to\E(K)$ such that
\[
        \pi P=\pi,\qquad
        P F=0 \quad\text{if } F^{(i)}|_K=0\quad(0\le i\le b).
\]
\item Condition \eqref{eq:W} holds.
\end{enumerate}
Both $\ker\pi$ and $\V(K)$ always have absolute bases.
\end{theorem}

\begin{theorem}\label{thm:ambient}
For \eqref{eq:lac} there is a continuous linear right inverse
of $C^\infty(\R)\to\V(K)$ if and only if \eqref{eq:B} holds.
\end{theorem}

Condition \eqref{eq:B} implies \eqref{eq:W}, and the two
are equivalent when $q_{j+1}/q_j$ is bounded. They differ in
general. For $q_j=2^j$ we have $B_h(j)<1$ for every $h$ and
$q_{j+2}=4q_j$, so \eqref{eq:W} fails. This proves the claim
of Theorem~\ref{thm:first} after Theorem~\ref{thm:test}
and the complemented-subspace assertion below.

\section{Finite input order and the obstruction}\label{sec:sp}

\subsection{Seminorms}
Use real scalars. The same arguments work with complex scalars.
Write $\J f$ for the full jet on $K$ and take a compact box $I$
containing $K$ in its interior. For $f$ smooth put
$\|f\|_u=\max_{|\alpha|\le u}\|\partial^\alpha f\|_I$.
By Whitney's theorem \cite{Whitney} and the open mapping
theorem, $\E(K)$ is the Fr\'echet quotient by the closed ideal
of functions flat on $K$. In particular it is nuclear, since
$C^\infty$ is nuclear and nuclearity passes to Hausdorff
quotients \cite{MV}. We can use the infima of $\|f\|_u$
over representatives, both here and on $\V(K)$.
Indeed one may multiply by a fixed smooth cutoff supported
in the interior of $I$ and equal to one near $K$.

For the intrinsic topology, let $T_y^sF$ be the Taylor
polynomial of order $s$ of a jet $F$ at $y$ and put
\[
 p_s(F)=\max_{|\alpha|\le s}\sup_{x\in K}|F^\alpha(x)|
 +\max_{|\alpha|\le s}\sup_{\substack{x,y\in K\\x\ne y}}
   \frac{|F^\alpha(x)-\partial^\alpha T_y^sF(x)|}
        {|x-y|^{s-|\alpha|}} .
\]
The quotients in the second term tend uniformly to zero as
$|x-y|\to0$. Together with continuity of the components these
are the Whitney conditions. In particular $\ker p_s$ consists
of the jets vanishing through order $s$. A continuous seminorm
on $\E(K)$ is bounded by a constant times a finite sum of the
$p_s$.

Recall that a Fr\'echet space $E$ has $(\spa)$ if for every
continuous seminorm $p$ there exist a continuous seminorm
$q\ge p$ and a continuous linear $P:E\to E$ such that
\begin{equation}\label{eq:spa}
                 \ker q\subset\ker P,\qquad p(F-PF)=0
                       \quad(F\in E).
\end{equation}
By \cite[Proposition~5]{Vogt} every nuclear Fr\'echet space
with a basis has this property, as does every complemented
subspace of such a space. For the first assertion one can
use the absolute convergence of a basis in a nuclear Fr\'echet
space \cite[28.12]{MV}. Keep just the coordinates for which
the basis vector has nonzero $p$-seminorm. The corresponding
projection $P$ is continuous by uniform boundedness. The
seminorm obtained by adding to $p$ the sum of the $p$-seminorms
of the individual terms is continuous, again by uniform
boundedness applied to the finite sums of seminorms. Its kernel is killed by $P$.
Restriction followed by projection gives inheritance by
complemented subspaces.

Apply \eqref{eq:spa} with $p(F)=\|F^0\|_K$, and choose $b$
large enough to include all orders in a bound for $q$.
This proves (ii)$\Rightarrow$(iii)$\Rightarrow$(iv) in
Theorem~\ref{thm:test}. The same implications with multi-indices
hold for every compact set.

\subsection{A forced derivative}
Suppose (iv) holds. Write $p=b+1$ and $\mathcal T f=P\J f$.
There are an order $u$ and a constant $C$ such that
\begin{equation}\label{eq:low}
           \sup_j|(\mathcal T f)^{(p)}(x_j)|\le C\|f\|_u .
\end{equation}
For every $N\ge1$ there are $v=v_N$ and $C_N$ with
\begin{equation}\label{eq:force}
  |(\mathcal T f)^{(p)}(x_j)-f^{(p)}(x_j)|
                     \le C_N r_j^N \|f\|_v \quad (j\ge1).
\end{equation}
In fact $\mathcal T f-\J f$ has zero values, hence is flat
at $0$. A smooth representative of this difference has zeros
tending to $0$, which precludes a first nonvanishing Taylor
coefficient there. Apply $p_{N+p}$ to the difference using
the pair $x_j,0$ and use continuity. Neither an estimate on
the loss $v_N$ nor a single ambient linear choice of representatives
is needed.

\begin{proof}[Proof of (iv)$\Rightarrow$(v)]
If \eqref{eq:W} fails, there is a fixed $L$ such that for every
$h$ there are arbitrarily large $j$ with
\begin{equation}\label{eq:bad}
    \sum_{i=1}^h q_{j-i}<L q_j,\qquad
    q_{j+L}>(1+1/L)q_j.
\end{equation}
First choose an integer $A>u$ so large that
\begin{equation}\label{eq:choice}
         (1+1/L)(A-u)>D,\qquad D=A+p(2L-1).
\end{equation}
Next choose $N>D+2$, obtain $v$ from \eqref{eq:force}, and
fix $h>Lv$. Only now take $j\to\infty$ in \eqref{eq:bad}.

Fix a smooth cutoff $\chi$ supported in $(-1/c,1/c)$ and
equal to one on a neighborhood of $[-1,1]$. Use
\begin{align}
       f_j(t)&=\chi(t/r_{j-h})\,t^A
                         \prod_{i=j-h}^{j+L-1}(t-x_i)^p,
                   \label{eq:f}\\
       g_j(t)&=\chi(t/r_{j+L}) f_j(t). \label{eq:g}
\end{align}
At the nodes before $j-h$ both vanish in a neighborhood.
At the next $h+L$ nodes both vanish through order $b$.
At all later nodes and at zero they coincide in a neighborhood.
Therefore
\begin{equation}\label{eq:Teq}
                       \mathcal T f_j=\mathcal T g_j .
\end{equation}

All constants below may depend on the fixed $h$. The product in
\eqref{eq:f} has bounded coefficients and fixed degree. On the
support of the smaller cutoff the first one is constant for
large $j$. Differentiating there gives
\[
  \|g_j\|_u\lesssim r_{j+L}^{A-u}=o(r_j^D),
       \qquad
  \|f_j\|_v\lesssim r_{j-h}^{-v}\le r_j^{-1}.
\]
The first estimate uses \eqref{eq:choice}, the second uses
$h q_{j-h}<Lq_j$ and $h>Lv$. Combining \eqref{eq:low},
\eqref{eq:force} and \eqref{eq:Teq} gives
\[
                            |f_j^{(p)}(x_j)|=o(r_j^D).
\]
But exactly $p$ differentiations are needed to remove the root
at $x_j$. Hence
\begin{align*}
  |f_j^{(p)}(x_j)|
   &=p!\, r_j^A
          \prod_{\substack{j-h\le i<j+L\\i\ne j}}
                       |x_i-x_j|^p\\
   &\ge p!(1-c)^{p(h+L-1)} r_j^{A+p(L-1)}
            \exp\left(-p\sum_{i=1}^h q_{j-i}\right)
    \ \gtrsim\ r_j^D .
\end{align*}
Here we used
$|x_i-x_j|\ge(1-c)\max(r_i,r_j)$ for $i\ne j$.
This is the contradiction.
\end{proof}

The argument uses only the assumptions in (iv). There is no
requirement that $P$ be a projection, or that it preserve any
derivative at an isolated point.

\subsection{An intrinsic proof for the squaring sequence}\label{sec:intrinsic}
There is a second proof of the obstruction in
Theorem~\ref{thm:first}. It uses no cutoffs or moving choice of
window. It works whenever $0<x_1\le1/6$ and $x_{j+1}=x_j^2$.
We record it also to specify precisely the statement proved in
the formal companion.

Normalize the entries of a jet by factorials. Write $a_k$ for
the entries at zero and $b_{ik}$ for those at $x_i$.
A bound $M$ through order $m$ means $|a_k|\le M$ for $k\le m$
and
\begin{equation}\label{eq:explicit}
 \left|b_{ik}-\sum_{\ell<s}\binom{\ell}{k}a_\ell x_i^{\ell-k}\right|
      \le M x_i^{s-k}\qquad(i\ge1,\ 0\le k\le s\le m).
\end{equation}
Terms with $\ell<k$ are zero. At $s=k$ this controls
$|b_{ik}|$. Finiteness at every order defines the Whitney
space and these bounds give its topology. In one direction use
a smooth representative and Taylor's theorem. Conversely,
to check the remainder of order $m$ replace the data at each
of the two points by those of the same degree $m$ polynomial
$\sum_{\ell\le m} a_\ell t^\ell$. The errors in component
$k$ at $x_i$ are $O(x_i^{m+1-k})$ by \eqref{eq:explicit}
at $s=m+1$. The distance between different sites is at least
a fixed multiple of the larger modulus. Substitution in the
remainder gives the Whitney conditions with the seminorm bound.
The same comparison works against zero.

Suppose a map preserves the isolated values, gives equal
outputs for inputs equal through a fixed order $b$, and for
every $m$ has an output bound of the form $C_m M$ whenever
the input has bound $M$ through some $u_m$. These hypotheses
include the continuous linear operators in (iv). They allow
nonlinear maps as well. The isolated values force the same
origin coefficients by \eqref{eq:explicit} with $k=0$ and
successively increasing $s$.

Set $p=b+1$, $u=u_p$, $A=2u+2p+1$ and $D=A+2p$.
Use the polynomials
\[
                 Q_j(t)=t^A \prod_{i=1}^j(t-x_i)^p .
\]
Their absolute coefficients at order $\ell$ are at most
$2^\ell$, uniformly in $j$. This holds initially and is
preserved by multiplication by $t-x_i$ since $x_i\le1/2$.
Their jets $F_j$ thus have bound $3\cdot4^m$ through each
fixed order $m$. Indeed the tail in \eqref{eq:explicit} at a
site $x$ is at most
\[
       \sum_{\ell\ge s}4^\ell x^{\ell-k}
                    \le 3\cdot4^s x^{s-k}.
\]
Form $G_j$ by setting the entire jet to zero at the first $j$
sites. Finite changes there preserve membership. These inputs
agree through order $b$. Since the origin coefficients vanish
below order $A$, on the remaining sites one can use the last
estimate starting at $s=A$ to get a bound for $G_j$ through
order $u$ of
\[
                 3\cdot4^A x_{j+1}^{A-u}
                     =3\cdot4^A x_j^{D+1}.
\]
Thus component $p$ of the common output at $x_j$ is
$O(x_j^{D+1})$. Comparing that output to $F_j$ by
\eqref{eq:explicit} at $s=D+1+p$ gives the same estimate for
component $p$ of $F_j$ there. Yet this component has modulus
\[
     x_j^A\prod_{i<j}(x_i-x_j)^p
                \ge x_j^A\left(\prod_{i<j}x_i\right)^{2p}
                \ge x_j^D,
\]
since $x_i-x_j\ge x_i^2$ for $i<j$ and
$\prod_{i<j}x_i\ge x_j$ by induction. This is impossible.

\section{One interpolation rule for all derivatives}\label{sec:rule}

We prove (v)$\Rightarrow$(i). The construction will also be
used to compare the two extension problems. Take $I$ large
enough to contain $[-3,3]$ in its interior. Put
\[
 d\in\NN,\qquad \sigma=c^d<1/4,\qquad B=2/(1-\sigma).
\]
Thus $B\sigma<1$. For each $j$ write $x=x_j$, $r=r_j$ and
\[
         z_i=x_{j-di},\quad R_i=|z_i|,\quad
         1\le i\le l_j=\lfloor(j-1)/d\rfloor .
\]
These are earlier points in order of increasing modulus.
We have $r\le\sigma R_1$ when the list is nonempty, and
$R_i/R_t\le\sigma^{t-i}$ for $i\le t$.

\subsection{Choosing the nodes}
Let $m=m_j$ be the largest positive integer at most
$\sqrt{q_j}$ such that
\begin{equation}\label{eq:next}
                          q_{j+m}\le(1+1/m)q_j ,
\end{equation}
taking $m=0$ if there is no such integer. For data $f|_K$ form
the interpolation polynomial $P_j$ at the following distinct
nodes, in the indicated order,
\begin{equation}\label{eq:list}
             x_j,x_{j+1},\ldots,x_{j+m},z_1,\ldots,z_{l_j}.
\end{equation}
The first $m+1$ nodes will be called the initial block.
The order is used only in the estimates. In particular the rule
for $P_j$ does not depend on the derivative order or the
desired accuracy.

\begin{proposition}\label{prop:interp}
Assume \eqref{eq:W}. For every $p\ge0$ and $N\ge1$ there are
$v,C$ such that for all $j$ and all smooth $f$,
\begin{equation}\label{eq:uniform}
  \sup_{|t|\le 2r_j}|P_j^{(p)}(t)-f^{(p)}(t)|
                     \le C r_j^N \|f\|_v.
\end{equation}
Under the stronger condition \eqref{eq:B}, the estimate
also holds with the choice $m_j=0$ for all $j$.
\end{proposition}

In particular the assertion controls interpolation on the
other side of zero from the anchor. We give the estimates
because selecting a different sequence of polynomials for
each accuracy would not produce a section.

\subsection{Bounds for Newton terms}
Use the usual divided differences. An order $u$ divided
difference on $I$ has absolute value at most
$\|f\|_u/u!$, including repetitions, by the integral
formula or the real mean value theorem. When applying the
recursion at distinct nodes we may choose any two nodes for
the denominator. Choosing a largest and a smallest modulus
among the remaining nodes gives the following estimate.
Let $a_s$ be the coefficient of the Newton term that adds
$z_s$. For $0\le H\le s$,
\begin{equation}\label{eq:newton}
    |a_s|\le
      \frac{B^{s-H}}{\prod_{i=H+1}^s R_i}\,\|f\|_{m+H}.
\end{equation}
Indeed, after $k<s-H$ eliminations, at least one of
$z_{s-k},\ldots,z_s$ remains. The largest remaining modulus
is at least $R_{s-k}$ and every other modulus is at most
$\sigma$ times that largest one. The recursion costs at most
$B/R_{s-k}$. The remaining divided differences have order
$m+H$.

If $m\ge h\ge1$, continue for $m-h$ further eliminations
after using all $s$ steps. Any two nodes in the list are at
distance at least $(1-c)r^{1+1/m}$ by \eqref{eq:next}.
Consequently, with $C_0=2/(1-c)$,
\begin{equation}\label{eq:newton2}
  |a_s|\le \frac{B^s C_0^m r^{-(1+1/m)(m-h)}}
                    {\prod_{i=1}^s R_i}\,\|f\|_h .
\end{equation}

For $|t|\le 2r$ a factor $t-y$ with $y$ in the initial
block is bounded by $3r$. A product of factors with roots
among the $z_i$ is bounded by the product of the corresponding
$R_i$ times the fixed constant
\[
                C_\sigma=\prod_{i\ge1}(1+2\sigma^i)<\infty.
\]
For the $p$th derivative of a product of $k$ linear factors
we can use at most $k^p$ products with $p$ factors removed.
For $k<p$ the derivative is zero. In particular, when $m\ge p$
the Newton product multiplying $a_s$ has $p$th derivative
bounded on this interval by
\begin{equation}\label{eq:newprod}
          C_\sigma (m+s)^p 3^{m+1}r^{m+1-p}
                            \prod_{i=1}^{s-1}R_i .
\end{equation}
In taking the largest product of the bounds one may drop
the smallest factors first, using $r$ and the $R_i$ as the
sizes and keeping $3^{m+1}C_\sigma$ outside.

\subsection{A long initial block}
Fix $p,N$, and set $h=N+p+3$. Suppose $m\ge h$.
The interpolant on the initial block is exact on the Taylor
polynomial of $f$ through order $h-1$ at zero. Each $p$th
derivative of a Lagrange basis function there has modulus
at most
\[
     \frac{m^p (3r)^{m-p}}{((1-c)r^{1+1/m})^m}
                  \le m^p C_1^m r^{-p-1}
                     \qquad(|t|\le2r)
\]
for some $C_1$ depending on $c$. Taylor's remainder has size
$O(r^h\|f\|_h)$ at the nodes and its $p$th derivative has
size $O(r^{h-p}\|f\|_h)$ on the interval. Thus the error in
the $p$th derivative for the initial block is
$O((m+1)^{p+1}C_1^m r^{h-p-1}\|f\|_h)$.

For all the added terms combine \eqref{eq:newton2} and
\eqref{eq:newprod}. Since $1/R_s\le\sigma^s/r$, their total
contribution is bounded by
\[
  C C_2^m r^{h-p-1}\|f\|_h
                 \sum_{s\ge1}(m+s)^p (B\sigma)^s
\]
for a fixed $C_2$. Here we discarded a further factor
$r^{h/m}\le1$. The sum is $O_p((m+1)^p)$. Since
$m\le\sqrt{q_j}$, for every fixed $C_3>1$,
$(m+1)^{p+1}C_3^m\lesssim r^{-1}$. This proves
\eqref{eq:uniform} in this case.

\subsection{A short initial block}
Now take $m<h$. For fixed $p,N$ there is a fixed integer
$H>p+1$ such that at all sufficiently large indices in this
case,
\begin{equation}\label{eq:fixedH}
       l_j\ge H,\qquad
       \prod_{i=p+1}^{H-1} R_i\le r^N .
\end{equation}
Indeed choose an integer $L>\max(h,d(N+p+2))$. For large
$j$ it meets the bound $L\le\sqrt{q_j}$ but fails
\eqref{eq:next} with $m=L$. Thus the first alternative in
\eqref{eq:W} holds with a fixed window of length $w$
corresponding to $L$. Group its terms into blocks of length
$d$. Using $q_{j-i}\le q_j$ and monotonicity gives
\[
 Lq_j\le \sum_{i=1}^w q_{j-i}
       \le d q_j+d\sum_{i=1}^{\lfloor w/d\rfloor} q_{j-di}.
\]
Take $H=1+\lfloor w/d\rfloor$ and drop the first $p$ terms
in the last sum. This proves \eqref{eq:fixedH}. Under
\eqref{eq:B} the same proof works when $m$ is set to zero
without inspecting the later points.

Interpolate first on the initial block and $z_1,\ldots,z_{H-1}$.
At an arbitrary $|t|\le2r$ append $p+1$ copies of $t$ in the
Hermite interpolation formula. This gives the exact $p$th
derivative of $f$ at $t$, even if $t$ was already a node.
Each additional term has coefficient bounded by
$\|f\|_{m+H+p}$. In its differentiated product at most
$p$ of the original factors are lost. Replacing their sizes by
$r$ and $R_i$ as above, the largest possible product of
the remaining sizes is at most
$\prod_{i=p+1}^{H-1}R_i$. Indeed at least $H-1-p$ of the
earlier nodes remain and all sizes are less than one.
The constants are bounded since $m<h$. Thus the error for
this prefix is at most $C r^N\|f\|_{h+H+p}$.

For $s\ge H$ the differentiated Newton product is bounded by
$C(m+s)^p\prod_{i=p+1}^{s-1}R_i$. By \eqref{eq:newton}
the corresponding term is bounded by
\[
   C(m+s)^p B^{s-H} \|f\|_{m+H}
           \left(\prod_{i=p+1}^{H-1}R_i\right)\frac{R_H}{R_s}.
\]
Use $R_H/R_s\le\sigma^{s-H}$ and sum. This proves
\eqref{eq:uniform}. Finitely many initial indices cost only
a larger constant, since their interpolation nodes are fixed.
This completes the proof of Proposition~\ref{prop:interp}.

\subsection{Passing to jets}
At $x_j$ take the full jet of $P_j$. At zero take the jet
of any representative $f$ of the data. This is independent of
the representative by the accumulating zeros. The difference
from $\J f$ is zero at the origin, and each fixed component
is $O_N(r_j^N\|f\|_v)$ for every $N$, with $v$ allowed to
depend on the component and $N$.

For later use, a family $G$ of jets at the individual points,
zero at $0$, is a Whitney jet on $K$ if and only if
\begin{equation}\label{eq:rapid}
     \sup_j r_j^{-N}|G^{(p)}(x_j)|<\infty
                      \quad(p,N\ge0).
\end{equation}
These seminorms give the induced topology. Necessity follows
from the remainders at $0$ through order $N+p$. For sufficiency
use $|x_i-x_j|\ge(1-c)\max(r_i,r_j)$ in each remainder of
order $s$, with \eqref{eq:rapid} for $p\le s$ and $N=s+1$.
After division by the indicated power of the distance there
is still a factor $O(\max(r_i,r_j))$. The same argument with
one point zero proves all the assertions.

Thus we have constructed a continuous linear map from smooth
inputs to $\E(K)$ depending only on the values on $K$.
It passes to a continuous linear map on the quotient $\V(K)$.
The interpolation node $x_j$ is always present, so this is a
right inverse of $\pi$. This proves (v)$\Rightarrow$(i).

\section{Bases on the two sides of the sequence}\label{sec:bases}

The results of this section require only \eqref{eq:lac}.
The kernel of $\pi$ is flat at the origin. By \eqref{eq:rapid}
it is the product over $p\ge1$ of the spaces of sequences
$(u_j)$ with $\sup_j r_j^{-N}|u_j|<\infty$ for all $N$,
where $u_j$ is the $p$th derivative at $x_j$. The coordinate
vectors listed in any order give an absolute basis. Indeed
$\sum_j r_j<\infty$ and each seminorm involves only finitely
many derivative orders.

We give a direct basis calculation for $\V(K)$. For $k\ge0$
take
\[
 W_k(t)=\prod_{i=1}^k(t-x_i),\qquad
 d_k(f)=f[x_1,\ldots,x_{k+1}].
\]
Denote the infimum of $\|f\|_n$ over smooth representatives
by $|f|_n$. For $k\ge m$ the recursion at the nodes of
extreme modulus gives
\begin{equation}\label{eq:dcoef}
       |d_k(f)|\le |f|_m
              \left(\frac{2}{1-c}\right)^{k-m}
              \left(\prod_{i=1}^{k-m}r_i\right)^{-1}.
\end{equation}
As in \eqref{eq:newton}, the largest remaining modulus
after $i$ eliminations is at least $r_{i+1}$.

For $k>n$ put $R=r_{k-n}$ and choose a smooth cutoff
$\eta$ supported in $(-1,1)$ and equal to one on $[-c,c]$.
Then $\eta(t/R)W_k(t)$ has the same values on $K$ as $W_k$.
On its support the $i$th factor of $W_k$ is bounded by
$2\max(R,r_i)$. Dropping one factor or differentiating the
cutoff once costs at most a constant times $R^{-1}$ in the
product bound. Hence
\[
        |W_k|_n\le C_n (k+1)^n 2^k
                               \prod_{i=1}^{k-n} r_i ,
\]
since the last $n$ factors contribute $R^n$ before
differentiation. For fixed $n$ choose $m>n$ so that
$4c^{m-n}/(1-c)<1$. After multiplication by
\eqref{eq:dcoef} the remaining product is at most
$r_{k-m+1}^{m-n}\le c^{(k-m)(m-n)}$. Thus
\[
                  \sum_{k\ge0}|d_k(f)|\, |W_k|_n
                                  \le C_{m,n}|f|_m
\]
after including the finitely many initial terms.
Completeness gives absolute convergence. Newton interpolation
identifies the sum at each $x_i$, then continuity gives the
value at zero. Evaluation at the successive nodes proves
uniqueness. This is an absolute basis on $\V(K)$.

If $\pi$ has a continuous linear right inverse, the direct
sum of these two spaces is isomorphic to $\E(K)$.
Interleaving the two bases proves (i)$\Rightarrow$(ii) and
finishes Theorems~\ref{thm:test} and \ref{thm:first}.

\section{Extension to the ambient line}\label{sec:ambient}

We prove Theorem~\ref{thm:ambient}. For the necessary estimates
compare \cite[Proposition~4.4 and Example~4.7]{FJW}.
Here the lengths of the windows and the order of the
zero at the origin are separated.

\subsection{Why the backward condition is necessary}
Suppose $T$ is a continuous linear extension to smooth functions
of the values on $K$, written as an operator on smooth inputs.
Fix $b$ so that $\|Tf\|_0\le C\|f\|_b$. For every positive
integer $A>b$ there are $v\ge b,C_A$ with
\begin{equation}\label{eq:int}
             |(Tf)^{(A)}(0)|^2
                     \le C_A\|Tf\|_0\|f\|_v .
\end{equation}
Indeed, for any smooth $g$, Taylor expansion to order $2A-1$
on $[-t,t]$ bounds $|g^{(A)}(0)|$ by
$C_A(t^{-A}\|g\|_0+t^A\|g\|_{2A})$, by polynomial norm
equivalence after scaling. For $g=Tf$ choose
$t=(\|g\|_0/\|g\|_{2A})^{1/(2A)}$ when $\|g\|_0>0$,
and use continuity.

With $j>h$ and the cutoff of \eqref{eq:f} put
\[
 F(t)=\chi(t/r_{j-h})t^A\prod_{i=j-h}^{j-1}(t-x_i),
      \quad G(t)=\chi(t/r_j)F(t),
      \quad R=\prod_{i=j-h}^{j-1}r_i.
\]
They have the same values, so $TF=TG$. At the origin the
output agrees with $F$ to every order. We have
\[
 |F^{(A)}(0)|=A!R,\qquad
 \|F\|_v\lesssim_{A,h} r_{j-h}^{-v},\qquad
 \|G\|_b\lesssim_{A,h} r_j^{A-b}R .
\]
For the last bound rescale by $r_j$. Each root factor and
all its derivatives in the rescaled variable are bounded by
a constant times $r_i$ on the rescaled support. Substituting
in \eqref{eq:int} gives
\[
               (A-b)q_j\le
               \sum_{i=1}^h q_{j-i} + v q_{j-h}+O_{A,h}(1).
\]
Since $v$ is independent of $h$, choosing $h\ge v$ gives
$\liminf_{j\to\infty} B_h(j)\ge(A-b)/2$.
Letting $A$ increase proves \eqref{eq:B}.

\subsection{Gluing the polynomials}
Assume \eqref{eq:B}. Already for $L=1$ it gives
$q_j\le h q_{j-1}$ eventually, since
$B_h(j)\le h q_{j-1}/q_j$. Thus
\begin{equation}\label{eq:adj}
                     q_{j+1}\le D q_j\qquad (j\ge1)
\end{equation}
for some $D\ge1$. Use Proposition~\ref{prop:interp} with
$m_j=0$. Choose $1<\lambda<\min(2,1/c)$ and a smooth function
$\eta$ equal to one on $[-1,1]$ and zero outside
$(-\lambda,\lambda)$. Write $\eta_j(t)=\eta(t/r_j)$.
For $t\ne0$ put
\[
              U(t)=\sum_{j\ge1}(\eta_j(t)-\eta_{j+1}(t))P_j(t).
\]
At $x_j$ the only nonzero coefficient is that of $P_j$,
and it is one. The support of the $j$th difference lies in
$r_{j+1}\le|t|\le\lambda r_j$. At most two terms are active.
Near zero the differences sum to one. For fixed $p$ and
$N>Dp$ the contribution to $(U-f)^{(p)}$ there from a single
term is bounded by
\[
                    C r_{j+1}^{-p}r_j^N\|f\|_v
       \le C r_{j+1}^{N/D-p}\|f\|_v
       \le C |t|^{N/D-p}\|f\|_v
\]
by \eqref{eq:adj}. This tends to zero
to arbitrary order on choosing $N$. Thus $U(0)=f(0)$ gives
a smooth extension by the one-variable mean value theorem
applied successively to the derivatives. The estimates also
give continuity for each output seminorm, and the function
depends only on the values on $K$. It therefore defines a
continuous linear extension on the quotient. This proves
Theorem~\ref{thm:ambient}.

\section{Growth regimes and examples}\label{sec:examples}

\begin{corollary}\label{cor:adj}
Under \eqref{eq:adj}, conditions \eqref{eq:W} and
\eqref{eq:B} are equivalent.
\end{corollary}
\begin{proof}
Suppose \eqref{eq:B} fails. For a fixed $C\ge1$ there are
indices $j\to\infty$ and lengths $h\to\infty$ with
$B_h(j)< C$. Choose an integer $k>2C$.
Then $q_j>2q_{j-k}$ whenever $h\ge k$. At some index
$j-k\le i<j$ we have $q_{i+1}>2^{1/k}q_i$.
At the same time
\[
              B_{h-k}(i)\le C q_j/q_i\le C D^k .
\]
Fix $L>C D^k$ large enough that $1+1/L<2^{1/k}$.
At these indices $i$ both alternatives in \eqref{eq:W}
fail for every fixed window length once $h$ is large enough.
\end{proof}

\begin{corollary}[At least exponential growth]\label{cor:growth}
If $q_{j+1}/q_j\ge\lambda>1$ eventually, then $\E(K)$ has
no Schauder basis and \eqref{eq:seq} does not split.
\end{corollary}
\begin{proof}
For each fixed $h$, eventually $B_h(j)\le1/(\lambda-1)$.
Take $L>1/(\lambda-1)$ large enough that
$\lambda^L>1+1/L$.
\end{proof}

In the notation of \cite[\S7]{G22} take $q_j=\varphi(j)$
with $\varphi=\exp f$, where $f$ increases to infinity and
is either convex or concave. If $\varphi$ is outside the
subexponential class, $f(j)/j$ does not tend to zero.
For convex $f$ some positive secant slope is an eventual
lower bound for its unit increments. For concave $f$ the
unit increments decrease to the limit of $f(j)/j$, which
here is positive. Thus $q_{j+1}/q_j$ is eventually bounded
below by a number larger than one. This implies the separation
in \eqref{eq:lac} after a finite initial segment and puts
these sequences under Corollary~\ref{cor:growth}. Finite
changes of isolated points away from zero do not affect the
obstruction, since the tail is a complemented summand by
restriction and extension by zero across a gap. This gives
the negative answers for the remaining class in
\cite[\S11, pp.~64--66, (11.2)]{G25}. The positive basis result of
\cite[Theorem~8.1]{G22} concerns the subexponential class
with its stated regularity hypotheses.

\begin{example}[The two splittings differ]\label{ex:jump}
Start at $q_1=2$. At the indices $k=2^s$ for $s\ge1$ set
$q_k=q_{k-1}^2$, and otherwise use $q_k=q_{k-1}+1$.
Then \eqref{eq:lac} holds with $c=e^{-1}$. The unbounded
ratios rule out \eqref{eq:B}. Fix $L$ and take $h=2L+1$.
Eventually $[j-h+1,j+L]$ contains at most one jump.
If no jump occurs up to $j$ in this interval, the backward
sum divided by $q_j$ tends to $h$ along those indices.
Otherwise $q_{j+L}=q_j+L$, which gives the second alternative
in \eqref{eq:W}. Thus there is a section into jets and a
basis, but no extension of the values to smooth functions.
\end{example}

\begin{example}[Subexponential growth without a basis]\label{ex:slow}
Start again at $q_1=2$. For each $s\ge3$ double the previous
term at every index in $[2^s,2^s+s]$. Elsewhere add one.
There are $O((\log j)^2)$ doublings through $j$, so
$\log q_j=O((\log j)^2)=o(j)$. At the middle of the
doubling intervals every fixed backward window eventually
has normalized sum less than one, and the next two steps
multiply the depth by four. This violates \eqref{eq:W}.
For comparison $q_j=j^a$ with $a\ge1$ gives
$B_h(j)\to h$ for every fixed $h$ and both extensions exist.
\end{example}

\section{A rectifiable curve}\label{sec:curve}

It is useful to see the obstruction without any isolated
points. Use $x_j=r_j=e^{-2^j}$ and choose a smooth
nondecreasing function $\phi$ with
\[
 \phi(u)=0\ (u\le1/4),\qquad
 \phi(u)=1\ (u\ge3/4),\qquad
 \phi'(u)>0\ (1/4<u<3/4).
\]
For $s\ge1$ set
\begin{equation}\label{eq:arc}
 \begin{aligned}
 y(s)&=e^{-s}\sin(\pi s),\\
 x(s)&=x_j-(x_j-x_{j+1})\phi(s-j)\qquad (j\le s\le j+1).
 \end{aligned}
\end{equation}
Adjoin the origin to the image. The points $(x_j,0)$ lie
on the resulting set $A$. Any interval on which $x$ is
constant is contained in $[j-1/4,j+1/4]$ for some integer
$j$. The function $y$ is strictly monotone there with
nonzero derivative, since its critical points have fractional
part $\pi^{-1}\arctan\pi\in(1/4,3/4)$. Thus the parametrization
is injective and regular for finite $s$. On each piece the
derivatives of $x$ of any fixed order $k$ are bounded by
$C_k e^{-2^j}$ and those of $y$ by $C_k e^{-j}$.
The change $t=1/s$ therefore gives a smooth parametrization
on $[0,1]$, flat at $t=0$. In particular the arc has finite
length.

The same argument below will apply to the closed curve $A'$
obtained by adding the polygonal path
\[
       (0,0),\quad (0,1),\quad (1,1),\quad (1,0),
                     \quad (x_1,0).
\]
Since $0<x(s)\le x_1<1$, $|y(s)|<1$ and the only point of
the arc with $x=x_1,\ y=0$ is the initial endpoint, the
path meets $A$ only at the two endpoints. Hence $A'$ is a
rectifiable Jordan curve.

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
Use $K=A$ or $A'$. If the Whitney space had $(\spa)$, we
would have an operator as in Theorem~\ref{thm:test}(iv) with
multi-indices through order $b$. Use \eqref{eq:low} and
\eqref{eq:force} for the pure $x$ derivative of order $p=b+1$
at $(x_j,0)$. The proof is unchanged, since the values on
this sequence alone force the pure $x$ derivatives at the
origin. Mixed derivatives there are immaterial.

Choose $A_0>u$ so that $2(A_0-u)>D=A_0+p$,
then $N>D+3$, $v=v_N$ and finally $h$ with $v\,2^{-h}<1$.
Let $\chi$ be one near $[-1,1]$ and supported in $(-2,2)$,
and let $\psi$ be smooth, one near zero and supported in
$(-1,1)$. Take
\begin{align*}
 f_j(x,y)&=\chi(x/x_{j-h})\,\psi(e^{j+2}y)\,
                   x^{A_0}\prod_{i=j-h}^j (x-x_i)^p,\\
 g_j(x,y)&=\chi(x/x_{j+1}) f_j(x,y).
\end{align*}
On a part of \eqref{eq:arc} where $x$ varies between $x_i$
and $x_{i+1}$, $i\le j$, we have
$|y|\ge e^{-i-1}/\sqrt2>e^{-j-2}$. Thus the difference is
zero near those parts. For $s\ge j+1$ the two functions agree
near the arc, as $x\le x_{j+1}$. On the remaining vertical
pieces either the first cutoff vanishes in a neighborhood or
the factor $(x-x_i)^p$ kills all derivatives through order $b$.
On the added path the two functions agree locally for large $j$.
Consequently $\mathcal T f_j=\mathcal T g_j$.

The new cutoff costs at most $C_v e^{v(j+2)}$ in the large
norm, which is $o(x_j^{-\eps})$ for every $\eps>0$.
We get $\|f_j\|_v\lesssim x_j^{-2}$ and
$\|g_j\|_u\lesssim e^{u(j+2)}x_j^{2(A_0-u)}=o(x_j^D)$.
On the other hand
\[
       |\partial_x^p f_j(x_j,0)|
       =p!\,x_j^{A_0}\prod_{i=j-h}^{j-1}(x_i-x_j)^p
                          \gtrsim x_j^D
\]
because $\sum_{i=j-h}^{j-1}2^i<2^j$.
This contradicts \eqref{eq:low} and \eqref{eq:force},
and proves failure of $(\spa)$ for both sets.
\end{proof}

Here the Whitney space is taken in the ambient plane.
The single nonregular endpoint of the arc is essential
to this example. The smooth parameter does not give a
smooth coordinate there.

\section*{Formal companion}
\addcontentsline{toc}{section}{Formal companion}
\noindent\href{https://github.com/AxelHu/lean-formalizations/tree/9e05bfa8ef8d61709523047bea3ffacd8e6ad04e/jet-bases}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/9e05bfa8ef8d61709523047bea3ffacd8e6ad04e/jet-bases/JBObstruction.lean}{Formal statements}\par
The Lean proof of Section~\ref{sec:intrinsic} uses zero-based
indices and the bounds \eqref{eq:explicit}. The principal
statements in the namespace \texttt{JetBases} are
\texttt{no\_finite\_input} and \texttt{no\_value\_lift\_exp}
in \texttt{JBObstruction}. They rule out the map on the
specified arrays, including the sequence \eqref{eq:first}.
The polynomial estimates, finite modifications and recovery
of the coefficients at zero are proved there or in the four
imported local modules. The identification of these bounds with
the usual Whitney topology, the implication from existence of a
basis, and the other results of the paper are proved or cited
in the text. The formal result does not use Vogt's theorem
as an axiom.

\phantomsection\end{document}